\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.03in,top=.95in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Verifying Masked Softmax Attention with One Weighted Lookup},
 pdfauthor={Guy Zyskind},pdfsubject={Verifiable computation and quantized attention}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\src}{https://github.com/guyz/papers/tree/main/2026/mpc/masked-attention}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{21}\selectfont Verifying Masked Softmax Attention\\with One Weighted Lookup}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\rightmargin}{1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How can a client verify a causal attention head without forming its score
matrix? We give a protocol for public quantized queries, keys and values.
A random projection turns all output numerators and denominators into one
instance of Soukhanov's Logup$^*$. We arrange the lookup addresses so the
verifier can evaluate both input polynomials by maintaining weighted sums of
the keys and projected values. With $u$ intervals of key visibility and a constant number of query labels
per row, this step takes $O((n+u)d)$ operations on $n$ query rows of width $d$.
The schedule also handles sliding windows.

For $n\ge 2$ a power of two, a causal head uses a single tree with $n^2/2$
leaves and a separate check of $n/2$ entries against one key. The protocol requires no commitment to a score or weight matrix. Verification takes $O(nd+T+\log^2 n)$ work
including a histogram of cost $T$. At fixed input precision, $T=O(d)$
for the sparse representation. The implementation uses one fresh verifier
challenge and Fiat--Shamir for the other coins in the classical random-oracle
model. For inputs in $[-127,127]$ and $d=256$, we also certify shorter
rounded outputs by reducing a sum of squared errors per row to the same
lookup. The absolute error is at most $0.0021$ per coordinate against real
softmax on those inputs. On ten 16,384-token Qwen3.5 segments, rounding
reduced server traffic by 40.6--43.3\%. Median GPU-assisted proving
time on an Apple M5 Max rose from 161 to 166 ms.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
I asked whether one verifier challenge, linear verification without
recomputing the scores and a fast prover could be achieved together.
I chose to pursue the weighted lookup and causal layout, requested a
comparison with prior work and GPU measurements, and asked that the
rounded-output extension be checked and integrated into this paper.

GPT-6 in Codex developed the reduction, the interval layouts and the
sum of squares argument for rounded outputs. It identified the overlap
with Logup$^*$ and earlier triangular storage methods. It drafted the
proofs and manuscript, implemented and tested the CPU and Metal provers,
ran the comparisons and formalized selected arguments in Lean.
\vfill
\noindent\small\copyright{} Guy Zyskind.
Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\quad\href{\src}{Code, data preparation and formal proofs}.
\clearpage
\pagenumbering{arabic}
\section{Introduction}
A client knows three $n$ by $d$ integer matrices $Q,K,V$ and a public mask.
For each query $i$, write $J_i$ for its nonempty set of visible keys.
Given a public positive scale $a$, the client wants to check the coordinates
\begin{equation}\label{eq:real}
 X_{i\ell}=
 \frac{\sum_{j\in J_i}\exp(a\langle Q_i,K_j\rangle)V_{j\ell}}
      {\sum_{j\in J_i}\exp(a\langle Q_i,K_j\rangle)} .
\end{equation}
For a causal head, $J_i=\{0,\ldots,i\}$. A direct evaluation visits
$n(n+1)/2$ pairs. Can verification use only a few passes over the public
matrices and an integer table? We allow a prescribed absolute error in
each coordinate. Input quantization is outside that error budget.

\pa{The starting point}
A matrix product check can bring a claim about many outputs down to
one linear combination. The exponential still depends on a different
inner product at every visible pair. In a table implementation one
can treat those inner products, after a shift, as lookup indices.
Soukhanov's Logup$^*$ \cite{star} permits arbitrary field weights on the
indices. It moves the weights to the table by adding all weights with the
same index. Papini and Hab\"ock \cite{ph} give the fractional-sum tree
used to check this grouping.

A direct application in our public-input model places one index at each
position of an $n$ by $n$ square, with weight zero at masked positions.
It already admits a linear final check for a causal mask. Its tree still
has $n^2$ leaves. Merely listing the visible pairs in order saves positions
but loses the product of a row weight and a column weight that made the
last check inexpensive. For instance, the binary address of a pair in
row-major triangular order contains the offset $i(i+1)/2$.

\pa{Our contribution}
We give an attention reduction in which the random projection supplies
the lookup weights and a schedule for the mask supplies the addresses.
A key retains the same address column while it is visible. After all
tree challenges are known, its column weight therefore stays constant
over that interval. The verifier adds and subtracts the weighted key
only at interval endpoints. The same sweep evaluates the lookup
numerators. This eliminates separate proofs of a matrix of table
outputs and of its product with $V$.

For causal attention we pair short and long rows, remove one common
key from each short row and certify the removed entries by one
projected dot product. The remaining rectangle has exactly half as many
leaves as the square. Reordering the keys in its two parts gives two
prefix scans. The special role of the common key is important. Removing
arbitrary entries would generally leave a sum of unrelated dot products
to verify.

\begin{theorem}[Causal attention]\label{th:main}
Let $n=2^k$ with $11\le k\le14$, $d=256$, $Q,K,V$ have entries in
$[-127,127]\cap\mathbb Z$, and $2^{-16}\le a\le 2^{-7}$ be public binary64.
There is a complete protocol for returning ratios of integers within
$0.0022$ of \eqref{eq:real} in every coordinate. It uses a fractional-sum
tree of depth $L=2k-1$ over $\F_{2^{127}-1}$.
The verifier uses $O(nd+T+L^2)$ operations and no precomputed scores.
The prover computes the integer attention sums and does $O(n^2+nd+T)$
additional field and word operations. Here $T$ is the cost of reading and
checking the weighted histogram, after preparing the public table.

With the hash model of Section~\ref{sec:sound}, the prover first sends the
integer answers, row shifts, side column and histogram. The verifier sends
one field element. The response consists of $1+4L+L(L-1)$ field elements.
The acceptance error for an incorrect answer is bounded in
Theorem~\ref{th:sound}.
\end{theorem}

If the client only needs a normalized answer, we can replace the exact
numerators by rounded codes. Theorem~\ref{th:rounded} certifies their
error by reusing a sumcheck evaluation in the same lookup. The denominator
remains exact. The verifier need not check a division per coordinate.

The finite parameter choices give explicit precision and wire bounds.
Sections~\ref{sec:reduce} and~\ref{sec:layout} apply more generally to
bounded integer kernels over a sufficiently large field. They show where
the linear verification cost comes from as the sequence grows.
The client makes no secret preprocessing pass. This protocol checks one
head. It provides no privacy and no guarantee about the implementation
that produced an accepted answer.

\subsection{Related work}
\pa{Lookups and inference}
The weighted histogram, its rational identity and the idea of avoiding
a commitment to the looked-up vector are in Sections 2--4 of
Logup$^*$ \cite{star}. We use its general pushforward identity.
The equality weights in its indexed evaluation example are replaced
here by products involving the projected values of the attention head.
We send the relatively small histogram in full. Our two input arrays
to the fractional-sum protocol are virtual in the sense that the verifier
evaluates them from the public data and the first message.

Sun, Li and Zhang \cite{zkllm} prove attention using tensor lookups and
a decomposition of the softmax computation. DeepProve \cite{deep}
includes a claim on the intermediate softmax tensor and reduces the value
product separately. Sable \cite[Section 6.4]{sable} already keeps only
tiles on or below the diagonal and treats scores as virtual. It commits
probabilities per tile, handles the diagonal with a mask and has a separate
reduction for numerators and denominators. Its $128$ by $128$ tiles use
$n(n+128)/2$ slots for $128\mid n$. FlashProve 2 \cite{flash} also uses a
triangular list of tiles, with 32 positions per side. These systems
address larger inference relations. In particular, we do not infer a
factor of two over tiled provers from a comparison to a square.
Ziv Meets Sumcheck \cite{ziv} addresses floating-point inference, whereas
our comparison is to the real function on integer inputs.

\pa{Layouts}
Rectangular storage of triangles predates this application.
Jung and O'Leary \cite[Section 3.3]{jung} rotate a subtriangle by
$180$ degrees to fill a rectangle. Their even-order rectangle has
dimensions $n/2$ by $n+1$ up to transposition. Rectangular full packed
storage \cite{rfp} uses related triangular rearrangements. Pairing
opposite query blocks also balances causal attention work in context
parallelism \cite{mega}. The interval assignment below is the usual
interval partitioning algorithm \cite{kt}, and a rolling cache modulo a
window width is used by Mistral \cite{mistral}. Our use of these layouts
is to preserve an efficiently evaluable multilinear extension for
\emph{both} weighted fractions and score gaps, with a power-of-two
domain for the causal tree.
\section{From outputs to one weighted lookup}\label{sec:reduce}
Take a public nonnegative integer table $W$ indexed by $0,\ldots,U$.
Let $B$ bound the absolute inner products and require each claimed
center $m_i$ to lie in $[-B,2B]$. In the implementation $U=3B$.
Use an odd prime $p$ large enough that $[-2B,3B]$ embeds injectively
in $\F_p$, every row has fewer than $p$ positions, and twice the absolute
bounds on the integer sums below are less than $p$. The implemented
bounds appear in Section~\ref{sec:precision}.

Write $V'_j=(1,V_j)$ and put $s_{ij}=m_i-\langle Q_i,K_j\rangle$.
We require $0\le s_{ij}\le U$ on visible pairs and claim
\begin{equation}\label{eq:integer}
 A_{i\ell}=\sum_{j\in J_i} W(s_{ij})V'_{j\ell},
 \qquad D_i=A_{i0},\qquad Y_{i\ell}=A_{i\ell}/D_i\quad(1\le\ell\le d).
\end{equation}
The last quotient is over the reals. The protocol checks the integers
in the first equality and the sizes of the entries. It requires $D_i>0$.

\pa{Projection}
Index from zero and pad to powers of two with zeros as needed. For a
binary index $e$ and a point $z$, let
$\chi_z(e)=\prod_t(e_t z_t+(1-e_t)(1-z_t))$. The multilinear extension
of an array $f$ at $z$ is $\widetilde f(z)=\sum_e\chi_z(e)f(e)$.
Fix $A,m$, any side data and the histogram extent before sampling
independent uniform points $u,v$ of lengths $k=\lceil\log_2 n\rceil$
and $h=\lceil\log_2(d+1)\rceil$. Define
\[
 \alpha_i=\chi_u(i),\qquad \beta_\ell=\chi_v(\ell),\qquad
 b_j=\sum_{\ell=0}^d\beta_\ell V'_{j\ell}.
\]
Expanding the projection of \eqref{eq:integer} and exchanging two sums
gives the single equality
\begin{equation}\label{eq:project}
 \sum_{i,\ell}\alpha_i\beta_\ell A_{i\ell}
 =\sum_i\sum_{j\in J_i}\alpha_i b_j W(s_{ij}).
\end{equation}
The constant lane lets the same check certify the denominators. It also
prevents an invalid gap from hiding behind a zero value vector.

\pa{Grouping}
For the moment put every pair in a rectangular array of addresses $e$.
Section~\ref{sec:layout} specifies the assignment. The causal variant
first subtracts an authenticated side contribution from \eqref{eq:project}.
For address $e$ holding pair $(i,j)$ set $c_e=\alpha_i b_j$ and
$s_e=s_{ij}$. A vacant slot has $c_e=s_e=0$. The prover sends the nonzero
entries of
\[
 H_t=\sum_{e:s_e=t} c_e .
\]
The verifier checks the remaining left side of \eqref{eq:project}
against $\sum_t H_t W(t)$. All transmitted indices must be in the
declared table. An absent entry means zero. The first message of the one-challenge version is now fixed, including $H$.

\pa{One challenge}
For the concrete parameters, the verifier samples an integer $r$ uniformly
in $[2^{24},p-2^{24})$ and sends it as a field element. This excludes
every possible index and every possible signed gap, even for a dishonest
center. More generally use a public sampling set $\mathcal R$ disjoint
from those two sets. Check the Logup$^*$ identity \cite{star}
\begin{equation}\label{eq:rat}
 \sum_t\frac{H_t}{r-t}=\sum_e\frac{c_e}{r-s_e}.
\end{equation}
The verifier computes the left side directly. The right side is certified
by the tree in Section~\ref{sec:tree}. Its only checks against the
underlying arrays are one evaluation each of the multilinear extensions
of $c_e$ and $r-s_e$ at a common point. The prover needs no commitment
to the score or exponential arrays.

\section{Layouts with a linear final check}\label{sec:layout}
Write a rectangular address as $(x,j)$. Here $j$ denotes an address
column, which may differ from the original key index. Concatenation of
the row and column bits factors the terminal interpolation weight as
$\rho_x\sigma_j$. These weights sum to one over the rectangle, including
vacant slots. It suffices to compute
\begin{equation}\label{eq:two}
 C=\sum_{x,j}\rho_x\sigma_j c_{xj},\qquad
 S=\sum_{x,j}\rho_x\sigma_j s_{xj}.
\end{equation}
The required pair is $(C,r-S)$.

\subsection{Intervals of key visibility}
Consider a public list of $R$ rows of addresses. Row $x$ specifies
at most $b$ query indices $i(x,h)$, one per label $h$. A record
$(h,t,l,u)$ assigns key $t$ to label $h$ during the half-open interval
$l\le x<u$. It represents the edges $(i(x,h),t)$ at those rows.
Every active label names a query in the current row. The schedule describes the public mask. Its records must
enumerate the required pairs once, except for any separately handled
pairs. We never accept an unchecked schedule from the prover.
Let $M$ be the number of records and $w$ the maximum number active at
any row. Let $R'$ and $w'$ be $R$ and $w$ rounded up to powers of two.

\begin{theorem}[Interval layout]\label{th:interval}
For $R,w>0$ there is a rectangular lookup domain of $R'w'$ slots
for which the verifier computes \eqref{eq:two} in
$O((n+M+bR)d+R'+w')$ operations, including computing the projections.
The public layout can be constructed in $O(M+R+w)$ word operations.
The field work to prove the fractional sum after forming its leaves is
$O(R'w')$.
\end{theorem}
\begin{proof}
Bucket interval endpoints by row. Release the columns of ending intervals
before assigning a free column to each starting interval. If none is
available, create a column. Whenever a new column is needed, all previous
columns are occupied, so the total never exceeds $w$. This is interval
partitioning \cite{kt} with integer endpoints. A stack of free columns
and the endpoint lists give the stated work. Ties can be resolved in
input order. A record retains its column $j$ throughout its lifetime.

For each label maintain a scalar mass $F_h$, a scalar projected value
$G_h$ and a vector $P_h$ of length $d$, initially zero. When the record
for key $t$ in column $j$ begins, add
\[
       \sigma_j(1,b_t,K_t)
       \quad\text{to}\quad (F_h,G_h,P_h).
\]
Subtract the same triple at its end. After processing the events for
row $x$, the nonzero contributions are exactly those of its active
records. Add
\begin{equation}\label{eq:updates}
 \rho_x\sum_h\alpha_{i(x,h)}G_h
 \quad\text{and}\quad
 \rho_x\sum_h\big(m_{i(x,h)}F_h-\langle Q_{i(x,h)},P_h\rangle\big)
\end{equation}
to $C$ and $S$, respectively, summing over the labels present.
Expanding the sums gives \eqref{eq:two}. Each record causes at most
two updates and each row at most $b$ contractions. All interpolation
weight vectors are generated by successive binary expansions in time
linear in their lengths. Section~\ref{sec:tree} gives the tree cost.
\end{proof}

\pa{Example}
With window size $w\le n$, key $t$ is visible during
$[t,\min(n,t+w))$. Assign column $t\bmod w$. At any row all visible
keys have distinct residues. Thus $M=n$, $b=1$, $R=n$, and the
lookup proof uses fewer than $2nw$ leaves for a power-of-two $n$.
The final check costs $O(nd)$ even if $w$ grows with $n$.
Permanently visible keys can instead have their own columns.
If a key leaves and later returns, use two records. An unstructured mask
can require as many records as edges and gives no such savings.

\subsection{A single tree for the causal triangle}
Let $n=2m$ be a power of two. Pair query $x<m$ with query $n-1-x$.
This gives $n+1$ visible pairs per address row, one more than a binary
row of length $n$. Put $(x,0)$ aside for each $x<m$. In the $m$ by $n$
rectangle use
\begin{equation}\label{eq:layout}
 (x,j)\longmapsto
 \begin{cases}
  (x,j+1) & j<x,\\
  (n-1-x,n-1-j) & j\ge x .
 \end{cases}
\end{equation}
The first case lists keys $1,\ldots,x$. The second lists keys
$n-1-x,\ldots,0$ in decreasing order. Together with the side column
this is a bijection onto the inclusive causal triangle. For example,
when $n=8$ and $x=2$, the row starts with keys 1 and 2 of query 2
and continues with keys 5 through 0 of query 5.

\pa{Side column}
The prover includes $g_x=s_{x0}$ in the first message, before the
projection, and the verifier checks $0\le g_x\le U$ and
\begin{equation}\label{eq:side}
 \sum_{x<m}\alpha_x(g_x-m_x)+
 \left\langle\sum_{x<m}\alpha_x Q_x,K_0\right\rangle=0.
\end{equation}
Subtract $b_0\sum_{x<m}\alpha_x W(g_x)$ from the left side of
\eqref{eq:project}. The histogram now covers exactly the rectangle.

\pa{Two scans}
For the first branch of \eqref{eq:layout} the key aggregate at row $x$
is $\sum_{j<x}\sigma_j K_{j+1}$. For the second branch it is
$\sum_{j\ge x}\sigma_j K_{n-1-j}$. Scan forward for the first and
backward for the second. Carry the mass and projected value in each
scan as in \eqref{eq:updates}. This is the interval construction with
two labels and a fixed assignment of columns. It never needs a loop over
all keys for any query. For comparison, the square layout sets
$c_{ij}=s_{ij}=0$ for $j>i$ and uses the one prefix
$\sum_{j\le i}\sigma_j K_j$ and its scalar counterparts. That check is
simpler but its tree has an extra level and twice as many leaves.
\section{Proving the fractional sum}\label{sec:tree}
We spell out the reduction to \eqref{eq:two} to fix the message order,
the prover cost and the exact error calculation. Use the binary
fractional-sum tree of Papini and Hab\"ock \cite{ph} and a layered
sumcheck as in GKR \cite{gkr,thaler}. The leaves are the pairs
$(c_e,r-s_e)$. A parent merges its children by
\[
 (A,B)\star(C,D)=(AD+BC,BD).
\]
The represented fraction is the sum of the child fractions. Induction
shows that the root denominator is nonzero and the root fraction equals
the right side of \eqref{eq:rat}. The prover sends a nonzero denominator.
The verifier multiplies it by the left side to get the claimed numerator.

At level $l$ there are $2^l$ parents, with the root at level zero.
Suppose the current claims are the two multilinear evaluations of that
level at $z\in\F_p^l$. After they are fixed, draw $\lambda$ and combine
the claims as numerator plus $\lambda$ times denominator. On Boolean
addresses the mixed parent is
\[
             f(A,B,C,D)=AD+BC+\lambda BD .
\]
Here $A,B$ are the two arrays at children ending in bit zero and
$C,D$ the arrays at children ending in bit one. Sumcheck reduces the
mixed claim to the weighted sum of this gate over the Boolean cube,
using weight $\chi_z$. Off the cube evaluate $f$ on the multilinear
extensions of the children. This gives degree at most two per variable
before the equality weight.

\pa{Two transmitted coefficients}
Write $z_0$ for the present coordinate of $z$ and
$E(X)=(1-z_0)(1-X)+z_0X$. Sum over the remaining Boolean suffix with
its equality weights. The resulting gate polynomial is
$g(X)=u+(v-u)X+wX(X-1)$. Maintain a scale $P$ starting at one and the
current mixed claim $T=P((1-z_0)u+z_0v)$. Send $U=Pu$ and $C'=Pw$.
For a fresh scalar $s$, replace the scale and claim by
\begin{align}
 P'&=Pz_0 E(s),\nonumber\\
 T'&=E(s)\big((z_0-s)U+sT+z_0s(s-1)C'\big).
 \label{eq:update}
\end{align}
Expansion gives $T'=P'g(s)$. This formula avoids division even at
a zero of $E$. The prover obtains $u$ from the four children at zero
and $w$ by applying $f$ to the four differences between the one and zero
endpoints. It then folds each child array by linear interpolation at $s$.

After all $l$ variables, the prover sends the two pairs at the folded
point. The verifier checks their mixed gate against the scaled terminal
claim. A fresh scalar $t$ interpolates the two child pairs, appending
$t$ to the point for the next level. At $l=0$ there are no variable
steps. After $L$ levels the verifier checks the pair by Section~\ref{sec:layout}.
Each level sends $2l+4$ field elements. Including the root gives
$1+4L+L(L-1)$ elements.

Forming each level from the next costs linear work in its size. At a
level the active table halves at each step. Suffix weights can be made
in linear work in the remaining size by binary expansion, or as a product
of two shorter vectors. Summing these geometric series first within
and then across levels gives $O(2^L)$ prover field work. Verification
of the reduction itself uses $O(L^2)$ operations.

\section{Soundness and order of messages}\label{sec:sound}
Consider the following public-coin protocol before replacing any draws
by hashes. Fix the public input, including its schedule and table.
The prover supplies its first claim, receives the two projection points,
sends $H$, receives $r$, then proves the tree with fresh public coins.
All tree draws are uniform in $\mathcal D=\{1,\ldots,p-2\}$.
The particular exclusion of $p-1$ is just an implementation choice.
The proof needs coordinates of $z$ to be nonzero and allows them to be one.

\begin{lemma}[Projection]\label{lem:bad}
If the side data, gap conditions or integer claims are false, except
with probability at most $(k+h)/p$ over the two projection points,
the side or table check fails or the transmitted histogram differs from
the true grouping on the union of signed gaps and allowed indices.
This holds even if the histogram is chosen after the projection.
\end{lemma}
\begin{proof}
Choose a defect from the first applicable case before the projection.
An incorrect side entry gives a nonzero multilinear discrepancy in
\eqref{eq:side}, since specializing the row point to the affected row
isolates the entry. Otherwise suppose a represented gap is outside the
declared domain. Fix one such gap and a row where it occurs. The
coefficient of this gap in the true grouping is a polynomial in the
two points. At that row and the constant lane it is a positive count
less than $p$. Thus it is nonzero as a polynomial. No permitted histogram
can have this coefficient unless it evaluates to zero.

In the remaining case all indices are valid. An incorrect integer
entry makes the discrepancy in \eqref{eq:project} nonzero at the
corresponding row and lane. Our size bounds ensure that it stays
nonzero in the field. A correct grouping would make the table side
equal to the true projected value. In each case a nonzero polynomial
of total degree at most $k+h$ must vanish. The polynomial zero bound
proves the claim.
\end{proof}

\begin{lemma}[Lookup and tree]\label{lem:tree}
Suppose two histograms differ and the union of their supports has at
most $s_*$ elements. Equality in \eqref{eq:rat} holds at a fresh $r$
with probability at most $(s_*-1)/|\mathcal R|$. A false intermediate
claim in the tree has probability at most $3/|\mathcal D|$ of becoming
correct at the next independent draw without an intervening rejection.
\end{lemma}
\begin{proof}
Multiply the difference of the two rational functions by the product
of the distinct linear denominators. The resulting polynomial has
degree at most $s_*-1$. At an index with nonzero discrepancy only its
own term survives, with all remaining factors nonzero.
If the rational sums disagree, any accepted nonzero root denominator
leaves a false pair at the root.

Mixing a false pair loses the discrepancy at at most one $\lambda$.
For \eqref{eq:update}, let $g$ denote the true gate polynomial at the
current prefix. The polynomial $T'(X)-P'(X)g(X)$ has degree at most
three. The sum of its values at zero and one is
\[
 z_0\big(T-P((1-z_0)u+z_0v)\big).
\]
In particular it is nonzero when the prior claim is false. This argument
also handles $z_0=1$. A terminal gate check on a false claim either
rejects or has at least one false child value. In the latter case an
affine discrepancy remains nonzero except possibly at one interpolation
point. The final evaluation on the public data is deterministic.
\end{proof}

\begin{theorem}[One live challenge]\label{th:sound}
In the classical random-oracle model, use independent, uniform challenge
draws indexed by the full transcript prefix and the draw's role.
Keep only $r$ as a live verifier draw, issued once after the first
message. For at most $q$ distinct oracle challenge queries including
verification, the probability of accepting a false integer relation is at most
\begin{equation}\label{eq:bound}
 \frac{s_*-1}{|\mathcal R|}
  +q\left(\frac{k+h}{p}+\frac{3}{p-2}\right).
\end{equation}
Here $s_*$ may be any uniform bound on the support union. For the
causal implementation take $s_*=\min(n^2,5B+1)$.
\end{theorem}
\begin{proof}
Model the two projection points first as one vector draw keyed by
the public input and first claim. Each new such draw has the exceptional
probability of Lemma~\ref{lem:bad}. An equivalent sequential argument
exposes one coordinate at a time. A nonzero multilinear polynomial in
the remaining coordinates can become identically zero at at most one
new coordinate value. The first defect and its polynomial depend only
on the claim, before these draws.

For each fresh query at a tree prefix, fix the prior messages and
coins encoded in the query. Whether its claim is false is then determined.
Lemma~\ref{lem:tree} bounds the probability of a transition to a correct
claim. This reasoning also applies to a prefix queried speculatively.
It can only be used if the prior coins in the prefix agree with replay.
Repeated queries do not add trials. A union bound over the fresh queries
gives the terms multiplied by $q$. The first message is fixed when the
verifier independently samples $r$, so the rational test contributes
only once. An accepted false relation requires one of these exceptional
events. For the support bound, each side has at most $n^2/2$ entries,
and all indices belong to $[-2B,3B]$.
\end{proof}

\pa{Transcript implementation}
This is a round-by-round argument of the kind studied in
\cite{canetti,attema}. The implementation hashes domain-separated
canonical encodings of the input, first claim and histogram. The
projection precedes the histogram digest. All later draws bind the live
point and the preceding messages and coins, with a sequence number,
role and rejection counter. The prover can therefore compute the
projection and send its claim and histogram together.
Sampling takes 127 bits and retries outside the appropriate range.
In the ideal hash model the first successful independent candidate is
uniform. Equivalently, for a union bound one can charge every fresh
candidate query individually, including candidates queried out of
order. In that interpretation use the total query count in place of
$q$ in \eqref{eq:bound}.

For transcript prefixes that use 256-bit binding digests, add a term
$O(q_{\rm all}^2/2^{256})$ for a collision or a successful prior guess
of a digest before its contents are fixed. Here $q_{\rm all}$ counts
all hash queries including verifier queries and retries. This is an
ideal-oracle calculation. Instantiating the hash with SHA-256 is a
heuristic. No quantum-oracle claim is made. Each restart with a fresh
live challenge costs another trial. Hashing $r$ as well removes the
exchange but also subjects the first term in \eqref{eq:bound} to the
query factor. We benchmark only the version with a live point.
\section{Certified integer approximation}\label{sec:precision}
We now specify the relation in Theorem~\ref{th:main}. Put
$B=127^2d$ and $b=k+16$. In particular $3B<2^{24}$.
All valid centers and gaps are integers. Set $U=3B$,
$W(0)=2^b$ and require for every $t\ge0$
\begin{equation}\label{eq:accuracy}
   |W(t)-2^b e^{-at}|\le 0.51,\qquad 0\le W(t)\le 2^b.
\end{equation}
For each lane of a row, let $L_{i\ell}$ and $H_{i\ell}$ be the smallest
and largest values among its visible keys. Define
\[
 R_i=\max_{\ell}\max\left\{
  \sum_{j\in J_i}(V_{j\ell}-L_{i\ell}),
  \sum_{j\in J_i}(H_{i\ell}-V_{j\ell})\right\}.
\]
Running extrema and coordinate sums give all $R_i$ in $O(nd)$ time
for the causal mask. The verifier checks
\begin{equation}\label{eq:min}
 \max\{1024|J_i|,232R_i\}\le D_i\le |J_i|2^b,\qquad
 |A_{i\ell}|\le 127D_i\quad(1\le\ell\le d).
\end{equation}
For a general schedule one may replace $R_i$ by $254|J_i|$ for
bounded values, avoiding the need to maintain extrema.

\begin{proposition}
Under \eqref{eq:integer}, \eqref{eq:accuracy} and \eqref{eq:min}, each
$Y_{i\ell}$ differs from $X_{i\ell}$ by at most $0.51/232$. Rounding
the ratio to the nearest multiple of $2^{-24}$ gives error less than
$0.0022$.
\end{proposition}
\begin{proof}
Fix $i,\ell$, abbreviate $X_{i\ell}=X$ and let
$w_j=2^b\exp(-as_{ij})$. The common center cancels in the real mean.
Subtracting its defining equation gives
\[
 D_i(Y_{i\ell}-X)=
 \sum_{j\in J_i}(W(s_{ij})-w_j)(V_{j\ell}-X).
\]
The true mean is between the two extrema. Convexity bounds
$\sum_{j\in J_i}|V_{j\ell}-X|$ by its larger endpoint value, at most
$R_i$. If $R_i=0$, the numerator of the difference is zero. Otherwise
divide the bound $0.51R_i$ by $D_i\ge232R_i$. The final rounding adds
at most $2^{-25}$.
\end{proof}

\pa{Completeness and centers}
The maximum visible score always works as $m_i$, since
$D_i\ge 2^b=65536n$ and $232\cdot254<65536$.
The prover may increase the center to shorten the integers it sends.
In the implementation it estimates a shift from the logarithm of the
ratio of the unshifted denominator to $1.01$ times the required minimum.
It caps the increase to keep the largest shifted gap below $nd$ when
possible and checks the resulting denominator. The maximum itself
remains a valid fallback. The proof requires no certified logarithm.
For the chosen parameters every absolute score is below $2^{23}$ and
every sum of absolute numerator terms is below $2^{52}$. Signed
differences of allowed entries and sums have unique zero in the field.

\pa{Public table}
Compute the degree-ten Taylor sum of $\exp(-a)$ as a rational and
round $2^{63}$ times this sum to the nearest integer $c$. The alternating
tail contributes at most $2^{63}2^{-77}/11!$, so
$|c-2^{63}e^{-a}|<1$. Starting at $S_0=2^{63}$, round
$S_tc/2^{63}$ to the nearest integer to get $S_{t+1}$. Since $c\le2^{63}$,
the state never increases. The error in units of the state grows by
at most $1.5$ per step. For $at<26$, round $S_t/2^{63-b}$ to form
$W(t)$. There are fewer than $2^{21}$ steps and $b\le30$, so the absolute
error is at most $1/2+1.5\cdot 2^{21}/2^{33}<0.51$.
For $at\ge26$ use zero, since $2^{30}e^{-26}<0.006$.
This table depends only on the public scale and precision. Preparing it
costs $O(1/a)$ word operations after computing $c$.

\pa{Wire format and complexity}
The extent is a 32-bit integer at most $3B+1$. For extent $T\le nd$
the histogram is a bitmap of $\lceil T/8\rceil$ bytes followed by a
16-byte field element per set bit, in order. For a larger extent send
only sorted 32-bit indices and nonzero 16-byte values. In that case let
$T$ denote the number of entries. Even a sparse message has at most
$3B+1=O(d)$ entries at fixed input precision, with a potentially large
constant. The verifier checks size, ordering and canonical encodings.
The prover may initialize up to $3B+1$ counters. Since $B=127^2d$,
this work fits the bound in Theorem~\ref{th:main}.

Each side gap and center takes four bytes. Each denominator takes six
bytes. A one-byte width specifies a minimal common signed bit width for
the $d$ remaining integers in its row, with minimum width two. These
integers are packed consecutively. The verifier checks the width,
ranges, actual message lengths and field representatives. The
interpolation weights, public input digest, projection, side check,
bounds and terminal check cost $O(nd)$. Adding the table and tree
checks proves the verifier bound. The tree and histogram account for
the claimed extra prover work, completing the proof of
Theorem~\ref{th:main}.
\section{Certifying rounded outputs}\label{sec:rounded}
A client that uses only the normalized answer can accept shorter integers.
The difficulty is to certify their accuracy without receiving the exact
numerators or proving a division for every entry. We send one sum of
squared errors per row. Sumcheck reduces these sums to a single residual
evaluation. Its final point supplies the row and lane weights of the
lookup, so no second proof of the score calculation is needed.

\begin{theorem}[Rounded causal outputs]\label{th:rounded}
Under the hypotheses of Theorem~\ref{th:main}, a second protocol returns
ratios within $0.0021$ of \eqref{eq:real} in every coordinate. It retains
the same asymptotic costs, one live challenge and the same reply.
Instead of exact numerators the first message contains signed codes of
at most 25 bits each, one 9-byte integer per row and an additional
$2(k+8)+1$ field elements. The bound is on the exact ratios represented
by the message. The protocol does not certify a particular rounding rule.
\end{theorem}

\pa{Claim and precision}
Keep the notation $A,D$ for the true integers in \eqref{eq:integer}.
Let $h_i=i+1$. The prover claims denominators $D_i$, signed codes
$q_{i\ell}$ and nonnegative integers $E_i$. Require
$2^b\le D_i\le h_i2^b$. Given a claimed denominator, put
\[
 t_i=\left\lfloor\frac{21D_i-1295400h_i}{80000}\right\rfloor,\qquad
 C_{i\ell}=t_iq_{i\ell},\qquad F_{i\ell}=A_{i\ell}-C_{i\ell}
 \quad (1\le\ell\le256).
\]
The client returns $C_{i\ell}/D_i$. It checks the two inequalities below
locally. The proof certifies the equality and the denominators.
\begin{equation}\label{eq:energy}
 |C_{i\ell}|\le128D_i,\qquad 0\le E_i\le64t_i^2,\qquad
 E_i=\sum_{\ell=1}^{256} F_{i\ell}^2 .
\end{equation}

An honest prover takes the maximum score as center and rounds
$A_{i\ell}/t_i$ to the nearest integer. Each residual then has magnitude
at most $t_i/2$, which gives the factor $256/4=64$. Since
$h_i\le n\le D_i/65536$, the argument of the floor is at least
$1.0107D_i/65536$. Hence $D_i/65536\le t_i<2^{33}$, using $n\ge2048$
and $D_i\le2^{44}$. These estimates give the claimed code width, the
bound on $C$ and $64t_i^2<2^{72}$. For any received codes satisfying
the checks, once the denominators and indices are correct,
$|F_{i\ell}|\le255D_i<2^{52}$. Thus the sum of squares is below
$2^{112}<p$, so the field equality in \eqref{eq:energy} implies integer
equality.

The choice of $t_i$ leaves space for the error in the exponential table.
The argument of Section~\ref{sec:precision} with $R_i\le254h_i$ and
$|F_{i\ell}|\le\sqrt{E_i}\le8t_i$ gives
\[
 \left|C_{i\ell}/D_i-X_{i\ell}\right|
 \le (8t_i+0.51\cdot254h_i)/D_i\le0.0021 .
\]
A final division rounded to binary64 adds at most $2^{-46}$ in these
units. A single sum of squares over all rows would allow a large error
to concentrate in a row with a small denominator.

\pa{Reduction to one lookup}
After fixing the claim, centers, side gaps and extent, draw
$z\in\mathcal D^k$ with $\mathcal D=\{1,\ldots,p-2\}$. Start with
$S=\sum_i\chi_z(i)E_i$. Index the $256$ residual lanes by the eight
bits of $\ell-1$. Use sumcheck on the square of the multilinear
extension of $F$, with equality weights on the row bits and ordinary
sums on the lane bits.

Eliminate the row bits first. At each bit let $g(X)$ be the sum over
the remaining Boolean suffix after substituting the earlier challenges
and $X$ for the current bit. It includes the equality weights only on
later row bits. The prover sends $c=g(0)$ and the quadratic coefficient
$w$. For row bit $j$ we have $S=(1-z_j)c+z_jg(1)$, so set
$f=c+(S-c)/z_j$. For a lane bit set $f=S-c$. After the two coefficients
are fixed draw $r'$ uniformly in $\F_p$ and update
\[
 S\ \gets\ (1-r')c+r'f+r'(r'-1)w .
\]
These substitutions give points $u\in\F_p^k$ and $v\in\F_p^8$.
The prover sends $e=\widetilde F(u,v)$ and the verifier requires $e^2=S$.
Only then draw an independent $\gamma\in\F_p$.

Use $\alpha_i=\chi_u(i)$, $\beta_\ell=\chi_v(\ell-1)$ for $\ell>0$ and
$b_j=\gamma+\sum_{\ell=1}^d\beta_\ell V_{j\ell}$. The new left side
of \eqref{eq:project} is
\begin{equation}\label{eq:rounded}
 e+\sum_i\alpha_i\left(\gamma D_i+\sum_{\ell=1}^d\beta_\ell C_{i\ell}\right).
\end{equation}
Substituting $e$ restores exactly the projection of the true numerators.
Subtract the side contribution and apply the same weighted histogram,
live challenge and fraction tree as before. The first message now includes
the coefficients and $e$ before the histogram. Successive tables of
residuals halve in size, costing $O(nd)$ prover operations. The verifier
uses $O(n)$ additional operations for the row claims and $O(k+8)$
for the reduction, besides its usual projections.

\pa{Soundness}
Use the hash model and query convention of Theorem~\ref{th:sound},
with a separate protocol label. Each coefficient pair precedes its
challenge in the transcript, as does $e$ before $\gamma$. For one live
challenge a bound for accepting a false relation is
\[
 \frac{s_*-1}{|\mathcal R|}+\frac{3q}{p-2}
\]
in the ideal model with full prefixes, where $q$ now also counts the
new challenge queries. Binding digests incur the same
additional term as in Section~\ref{sec:sound}. To see this, fix the
first applicable defect below before drawing $z$.

An incorrect side column gives a nonzero multilinear discrepancy in
$u$. Otherwise, for a fixed invalid main gap, its true histogram
coefficient has a coefficient of $\gamma$ equal to the multilinear
extension of its counts by row. At some row this count is positive and
less than $p$. A nonzero multilinear discrepancy can become identically
zero at at most one choice of the next coordinate. Once the count
survives, at most one $\gamma$ hides the gap. The same argument applies
to an incorrect denominator with valid gaps, since $e$ is fixed before
$\gamma$ and the coefficient of $\gamma$ in the discrepancy is the
projected denominator error.

With valid gaps and true denominators, a false energy vector gives a
nonzero multilinear discrepancy in $z$. If the current claim is false,
the supplied quadratic differs from the true polynomial, since their
weighted endpoint combinations or endpoint sums differ. It can restore
a true claim at at most two choices of the next coordinate. If the final
claim is false and $e^2=S$, then $e\ne\widetilde F(u,v)$ and
\eqref{eq:rounded} differs from the true projection. Thus in every case,
absent an exceptional draw, acceptance requires a false histogram.
Lemma~\ref{lem:tree} applies. At a fresh prefix the role of the draw
is fixed. The applicable exceptional event has at most three bad values,
including the tree transitions. Charging each fresh query once and the
live rational test once proves the bound and completes the proof of
Theorem~\ref{th:rounded}.

\section{Implementation and measurements}\label{sec:results}
We implemented the causal protocol on an Apple M5 Max in C++ and Metal.
The client runs on the CPU. The server uses the GPU for the two matrix
products, histogram accumulation, the large levels of the fraction tree
and their large sumcheck steps. The CPU selects the shifts, encodes the
answers, projects the outputs, hashes the transcript and finishes small
reductions. The implementation uses shared memory and waits for each
required GPU result before continuing. There is no external proving key.

\pa{Arithmetic}
The four 32-bit limbs of a field element store its little-endian value.
Field multiplication takes the low 127 bits of the full product and adds
the high part, using $2^{127}=1$ in the field. The GPU permits a redundant
representation of zero, which is normalized before CPU use. For each
histogram bin the GPU also keeps a fifth limb for carries. A wrap
contributes one unit to the next limb, even if other threads add to
that limb first. The total integer sum in a bin is less than
$2^{127}2^{28}$, so five limbs suffice. The last limb is multiplied by
two in the final reduction modulo $p$.

Signed 8-bit inputs are exactly representable in binary16. The score
products accumulate in binary32. To compute the value product we split
each $W(t)\le 2^{30}$ into three base-1024 digits, allowing the high
digit to equal 1024. At most 128 terms contribute to a digit sum
before conversion to signed 64-bit integers. The absolute product sum
is at most $128\cdot1024\cdot127<2^{24}$. Thus a binary32 accumulator
suffices for exact integer sums, even for the largest digit.
The weight and value product is reconstructed by integer shifts and
addition. The independent CPU path uses binary64 for that product.

\pa{Memory}
The largest layer has a simple description from the packed integer gaps
and the two projection vectors. We generate these leaf fractions when
building their parents, again at the first coefficient computation, and
once more for the first fold. That fold reuses the storage of the
previous level. Subsequent GPU steps combine folding and generation of
the two sumcheck coefficients. With $N$ leaves, storing all internal
pairs costs at most $32(N-1)$ bytes. This excludes the input, gaps,
matrix workspace and auxiliary storage. At $n=16{,}384$, allocated
Metal buffers totalled 5.51 GB for the rectangle and 10.35 GB for the
square. These counts cover Metal allocations only.

\pa{Workload}
We extracted individual full-attention heads from Qwen3.5-0.8B
\cite{qwen} on the WikiText-2 test split \cite{wiki}. Within each
matrix, we divided by its largest absolute entry divided by 127 and
rounded to signed integers. The product of the query and key scales
divided by 16 gives $a$. A first set consists of six previously selected
heads at 2,048 tokens. The scaling experiment uses nested prefixes of
a separate segment at query head zero of layer index three. We
quantized each prefix separately. These measurements concern one full
head at a time and exclude the rest of the network.

\begin{table}[ht]
\centering
\small
\caption{Median times in milliseconds, including integer answer formation
in each prover column. The answer column times that step alone in the
packed GPU run. Verification and server bytes are for the packed version.}
\label{tab:main}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{1}{c}{CPU}&\multicolumn{2}{c}{GPU-assisted}&
\multicolumn{1}{c}{GPU}&\multicolumn{1}{c}{CPU}&\\
\cmidrule(lr){3-4}
Tokens & Packed & Square & Packed & Answer & Verify & MB\\
\midrule
2,048 (six heads) & 70.67 & 30.08 & 24.05 & 1.53 & 7.53 & 2.71\\
\midrule
2,048 & 66.70 & 27.10 & 25.62 & 1.58 & 6.66 & 2.65\\
4,096 & 198.90 & 78.40 & 45.52 & 4.10 & 10.59 & 4.71\\
8,192 & 1,540.03 & 130.45 & 90.35 & 12.13 & 25.11 & 9.21\\
16,384 & 4,622.16 & 452.93 & 317.45 & 54.60 & 78.15 & 18.29\\
\bottomrule
\end{tabular}
\end{table}

\pa{Timing protocol}
Each variant ran in a separate process in shuffled order per input.
Table~\ref{tab:main} uses one warm-up followed by seven timed trials
per input, five at 16,384. The first row pools 42 trials per method.
CPU loops use up to eight scheduled tasks, with one BLAS thread per
call. The GPU handles coefficient sums with at least $2^{12}$ summands.
Each trial draws a new live challenge. Prover time includes drawing
that challenge locally and all CPU--GPU synchronization. Verification
includes decoding, hashing and returning the floating-point ratios.
File input, setup and network transport are excluded. The system was
shared with other work. Background load varied substantially, so the
CPU comparisons are descriptive, particularly at longer lengths.

At 16,384 tokens the packed run spent median times of 54.60 ms on the
answer, 41.17 ms on encoding and projection, 44.05 ms on the histogram,
32.38 ms on the tree and 148.70 ms on its proof. Medians need not add.
Public setup took 42.96 ms. Metal initialization and input preparation
took another 889 ms together in that process, including runtime shader
compilation. Its first proof took 578 ms. Reusing these inputs and
allocations matters for interpreting the warm timings.

\pa{Effect of packing}
The square control computes the same causal answer, skips dummy entries
in its histogram and uses the simpler prefix check of Section~\ref{sec:layout}.
Packing reduced the median prover time by 20\% on the six heads and
30\% at 16,384. Its verifier took 7.53 versus 6.08 ms and 78.15 versus
58.74 ms, respectively. For the long input the packed first message
contained 17,600,452 bytes of claims and 681,157 bytes of histogram.
The verifier sent 16 bytes and the prover replied with 12,976 bytes.
The total from the prover was 18,294,585 bytes versus 18,262,745 for the
square. Sending a side column costs more than the smaller tree proof
saves. Sending both packed messages takes at least 146 ms over
a 1 Gbit/s link before accounting for latency.

We also varied the crossover between CPU and GPU. After timing five
settings on the scaling inputs, we repeated the $2^{10}$ setting in
three batches of seven trials per method. The 16,384-token packed
median was 302.58 ms (range 263.11--360.56 ms), compared with 435.99 ms
for the square. Median verification took 63.86 and 48.77 ms respectively.
The crossover was chosen on these same inputs. These repeat trials are
separate from Table~\ref{tab:main}.

\pa{What the client saves}
The client avoids quadratic work but verification need not beat local
evaluation on an accelerator. On the long input even the exact integer
answer kernel in Table~\ref{tab:main} was faster than CPU verification.
An unproved MLX calculation with explicit binary32 scores took 19.54 ms
and had maximum observed absolute error approximately 0.04424 against a blocked
binary64 reference, exceeding the stipulated tolerance. The exact
integer answer column is the closer local comparison. The motivation is
verification of outsourced results when trust matters and the client has
limited resources. No comparison in this table measures a complete
inference service or a competing end-to-end proof system.

\pa{Rounded outputs}
We compared the two output formats on ten additional disjoint
16,384-token segments starting at offsets $16384i$, $0\le i<10$, in
the same test split. We used query head $i\bmod 8$ at layer three and
quantized each segment separately. Both methods use the packed tree,
the same Metal shader, a crossover at $2^{10}$ summands, 1,024 groups of
128 threads and parallel row encoders. Each method ran in a fresh
process per segment, alternating which ran first, with one warm-up and
five timed trials. Table~\ref{tab:round} pools 50 trials per method.
The two formats have different center rules and output guarantees.
Machine load and settings differed from the earlier layout experiment.
Only compare times within the same experiment.

\begin{table}[ht]
\centering\small
\caption{Output formats at 16,384 tokens. Medians include encoding and
decoding. Server traffic counts both messages in decimal MB. Each
client sends 16 bytes.}\label{tab:round}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Format & Server MB & Answer (ms) & Prove incl.\ answer (ms) & Verify (ms)\\
\midrule
Exact integers & 18.48 & 25.75 & 161.11 & 17.70\\
Rounded codes & 10.60 & 25.79 & 166.35 & 14.30\\
\bottomrule
\end{tabular}
\end{table}

Server traffic fell by 40.6--43.3\% across segments, with median
reduction 42.7\%. The extra proof occupies 720 bytes before the
histogram. Both formats use a 12,976-byte reply. The rounded prover
uses an additional $16nd$ bytes for its CPU residual array (64 MiB).
The first proof step on that array processes all $nd$ entries.
The larger fraction tree is unchanged. On these segments the largest
observed coordinate error against the binary64 reference was below
$0.000132$.

Adding the measured prover and verifier times and the serialization
time of all bytes at 1 Gbit/s gives median estimates of 329 and 267 ms,
respectively, with exact and rounded outputs. This calculation assumes
serial transfer and excludes network latency and setup. We did not
time a network. For scale, $nd$ binary16 values alone occupy 8.39 MB
without a proof. The rounded protocol verifies a tolerance and
does not return the exact intermediate numerators.

\section{Conclusion and Open Questions}
A single weighted lookup suffices both for checking exact integer sums
and for certifying coordinate errors in shorter normalized answers.
Maintaining key weights over intervals keeps the final verification
linear for causal and windowed masks. Can the rounded format approach
two bytes per coordinate including the histogram at the same precision?
Can one retain the communication pattern without hashing the internal
public coins?

\clearpage
\appendix
\section{Formal coverage and executable checks}
The \href{\src}{artifact} contains \texttt{checks/Attention.lean},
checked with Lean 4.36.0 and Mathlib revision \texttt{fc4f59e57}. All
names below are in namespace \texttt{Attention}. The proofs import
\texttt{Mathlib} and use its finite sums and products, field identities,
order and absolute-value inequalities, natural-number arithmetic and
polynomial normalization tactics. They do not import a soundness theorem
for a proof system.

\pa{Addresses and algebra}
\texttt{packing} is an equivalence of the rectangle plus the side column
with all causal pairs for arbitrary half-size $m$. Over finite index types
and a field, \texttt{projection} exchanges the three finite sums,
\texttt{lookup} groups a weighted lookup by index, and \texttt{side}
proves the aggregate side-column equation. \texttt{events} converts
cumulative starts minus ends to the active half-open intervals assuming
each start is at most its end. \texttt{key\_fold} proves the weighted
dot-product identity for an arbitrary mask and one row.

\pa{Proof steps}
\texttt{fraction\_merge} assumes both denominators nonzero.
\texttt{isolate} proves that the cleared numerator at a discrepant
index is nonzero given injective index values and a nonzero discrepancy.
\texttt{compressed} proves the update in \eqref{eq:update}.
\texttt{distinct} proves that correct continuations at both endpoints
force the preceding claim to be correct whenever $z_0\ne0$.

\pa{Numerical steps}
Over the reals, \texttt{spread} bounds the sum of absolute deviations
from a convex combination of the endpoints assuming both endpoint
bounds and the pointwise interval condition. \texttt{ratio} proves the
mean perturbation inequality given the two weighted-mean equations,
a positive rounded denominator, a uniform nonnegative weight error and
the deviation bound. The interval assignment algorithm, full tree
induction, probabilistic and hash arguments, table error, machine
arithmetic and executable code remain outside these formal results.

\pa{Rounded outputs}
Over a field, \texttt{residual\_projection} combines the projected
residuals with the claimed codes and denominators,
\texttt{recover\_endpoint} requires a nonzero selector coordinate and
\texttt{denominator\_mix} separates two affine coefficients given two
distinct roots. For natural numbers with $65536h_i\le D_i$ and
$65536\cdot2048\le D_i\le2^{44}$, \texttt{step\_bounds} proves the
step inequalities. For 256 integer residuals of magnitude below
$2^{52}$, \texttt{energy\_range} proves that their sum of squares is
below $p$. Over the reals, \texttt{rounded\_error} derives the coordinate
bound from a positive denominator, nonnegative step, row energy bound,
step inequality and the unnormalized table error inequality. These
lemmas do not formalize the entire residual sumcheck or its transcript.

\pa{Tests}
A separate integer implementation recomputed all 2,098,176 causal
scores and 526,336 claimed integers on each of the six heads. The maximum
observed error after rounding to 24 fractional bits was below 0.001519.
The audit compared 100,169 field operand pairs per invocation against
GMP and rejected 28 changed messages or inputs per head. For identical
inputs and challenges, the packed GPU and CPU runs produced byte-identical
claims, histograms and tree responses on all six heads and the four
scaling prefixes. A separate Python program compared the terminal sweep
against direct enumeration in 372 mask instances. These checks test the
implementation independently of the algebraic identities.

For the rounded format we compared the CPU and GPU transcripts under
a common live challenge on the same ten original inputs, the ten
additional segments and five generated edge cases. All matched.
Thirteen changes per input, including edits to the residual proof and
the live challenge, were rejected. A separate pass recomputed the
integer residuals, row energies and errors against a blocked binary64
softmax evaluation.

\begin{thebibliography}{99}
\small
\bibitem{attema}
T. Attema, S. Fehr and M. Kloo{\ss}.
\href{https://eprint.iacr.org/2021/1377}{Fiat--Shamir transformation of multi-round interactive proofs}.
Cryptology ePrint 2021/1377.

\bibitem{flash}
Anthropic.
\href{https://github.com/anthropics/FlashProve/blob/c0b901329435f3060a9b98720529ef1d5575ae69/readable/Protocol/Attention.lean}{FlashProve 2, attention tables and constraints}.
\texttt{readable/Protocol/Attention.lean}, definitions \texttt{triangle} and \texttt{attention}, 2026.

\bibitem{canetti}
R. Canetti, Y. Chen, J. Holmgren, A. Lombardi, G. N. Rothblum and R. D. Rothblum.
\href{https://eprint.iacr.org/2018/1004}{Fiat--Shamir from simpler assumptions}.
Cryptology ePrint 2018/1004.

\bibitem{deep}
N. Gailly et al.
\href{https://opencryptology.org/2026/1112}{DeepProve: Verifiable End-to-End Large Language Model Inference}.
Cryptology ePrint 2026/1112.

\bibitem{gkr}
S. Goldwasser, Y. T. Kalai and G. N. Rothblum.
Delegating computation: interactive proofs for muggles.
STOC, 2008.

\bibitem{rfp}
F. G. Gustavson, J. Wa\'sniewski, J. J. Dongarra and J. Langou.
\href{https://arxiv.org/abs/0901.1696}{Rectangular full packed format for Cholesky's algorithm: factorization, solution and inversion}.
arXiv:0901.1696, 2009.

\bibitem{mistral}
A. Q. Jiang et al.
\href{https://arxiv.org/abs/2310.06825}{Mistral 7B}.
arXiv:2310.06825, 2023.

\bibitem{jung}
J. H. Jung and D. P. O'Leary.
\href{https://api.drum.lib.umd.edu/server/api/core/bitstreams/812c7176-4616-4fb5-9059-4037e70d0513/content}{Exploiting structure of symmetric or triangular matrices on a GPU}.
University of Maryland, January 2008.

\bibitem{ziv}
H. Khodaiemehr, K. Bagheri and C. Feng.
\href{https://arxiv.org/abs/2611.29188}{Ziv meets sumcheck: zero-knowledge proofs of floating-point LLM inference}.
arXiv:2611.29188, 2026.

\bibitem{kt}
J. Kleinberg and \'E. Tardos.
\emph{Algorithm Design}, Section 4.1, interval partitioning.
Addison-Wesley, 2006.

\bibitem{wiki}
S. Merity, C. Xiong, J. Bradbury and R. Socher.
Pointer sentinel mixture models. ICLR, 2017.
\href{https://huggingface.co/datasets/Salesforce/wikitext}{WikiText-2 raw test split}.

\bibitem{mega}
NVIDIA.
\href{https://github.com/NVIDIA/Megatron-LM/blob/c9d54107881150a216deb1bdf54d0f3e1686aa56/megatron/core/utils.py}{Megatron-LM, context-parallel batch partitioning}.
\texttt{megatron/core/utils.py}, 2026.

\bibitem{ph}
S. Papini and U. Hab\"ock.
\href{https://opencryptology.org/2023/1284}{Improving logarithmic derivative lookups using GKR}.
Cryptology ePrint 2023/1284.

\bibitem{qwen}
Qwen Team.
\href{https://huggingface.co/Qwen/Qwen3.5-0.8B/tree/2fc06364715b967f1860aea9cf38778875588b17}{Qwen3.5-0.8B model checkpoint}, 2026.

\bibitem{sable}
T. Solberg.
\href{https://arxiv.org/abs/2611.14083}{Sable: A small-field sumcheck argument for bit-exact inference of large language models}.
arXiv:2611.14083, 2026.

\bibitem{star}
L. Soukhanov.
\href{https://opencryptology.org/2025/946}{Logup*: Faster, cheaper logup argument for small-table indexed lookups}.
Cryptology ePrint 2025/946.

\bibitem{zkllm}
H. Sun, J. Li and H. Zhang.
\href{https://arxiv.org/abs/2404.16109}{zkLLM: Zero knowledge proofs for large language models}.
ACM CCS, 2024.

\bibitem{thaler}
J. Thaler.
\href{https://arxiv.org/abs/1304.3812}{Time-optimal interactive proofs for circuit evaluation}.
CRYPTO, 2013.
\end{thebibliography}
\end{document}